\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,fancyhdr,xcolor,enumitem}
\usepackage[width=6.2in,height=9.02in,headheight=14pt,headsep=18pt,footskip=30pt]{geometry}
\definecolor{ink}{HTML}{1E4969}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdfauthor={Saman Farhat},pdftitle={Serial symmetric exchange in random bases with a prescribed order}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,itemsep=4pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F_q}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\trp}{^{\mathsf T}}
\newcommand{\dual}{^{-\mathsf T}}
\newcommand{\prob}{\mathbb P}

\makeatletter

\usepackage{unified-manuscript}
\renewcommand{\sfManuscriptRunningTitle}{Serial symmetric exchange in random bases with a prescribed order}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\@ifpackageloaded{hyperref}{\hypersetup{pdftitle={Serial symmetric exchange in random bases with a prescribed order},pdfauthor={Saman Farhat}}}{}}
\makeatother
\begin{document}
\sfManuscriptTitle{Serial symmetric exchange in random bases with a prescribed order}{Saman Farhat}

\begin{abstract}
Fix an ordered basis of an \(n\)-dimensional vector space over a
finite field. Choose a second basis uniformly at random. With
probability tending to one we can order the second basis so that
trading the two lists one pair at a time preserves both bases at
every step. The estimate is uniform over all finite fields. We give
a deterministic algorithm using \(O(n^3)\) field operations.
A greedy choice usually works until few columns remain. To finish
the exchange we set aside columns whose final coordinates in the
basis matrix and its inverse transpose agree. An intersecting
linear code guarantees a common pivot on the columns left at the
end of the greedy phase.
\end{abstract}

\section{The problem and the result}

Two people each hold a basis of the same vector space. They want
to trade their vectors one pair at a time. Both holdings must
stay bases, and every original vector must move exactly once.
Suppose the first person has already decided the order in which
to give up the vectors. Can the second person find a suitable order?

Let \(q\) be a prime power and write \(\F\) for the field of size
\(q\). Let \(X=(x_1,\ldots,x_n)\) and \(Y=(y_1,\ldots,y_n)\) be
ordered bases of \(\F^n\). We distinguish labels, even when a vector
appears on both sides. A \emph{symmetric exchange} is one trade that
preserves both bases. A \emph{full serial symmetric exchange} with
the order of \(X\) prescribed is a permutation \(\pi\) of the labels
of \(Y\) for which both
\[
 \{y_{\pi(1)},\ldots,y_{\pi(t)},x_{t+1},\ldots,x_n\}
 \quad\text{and}\quad
 \{x_1,\ldots,x_t\}\cup\{y_j:j\notin\{\pi(1),\ldots,\pi(t)\}\}
\]
are bases for every \(0\le t\le n\). A shorter serial exchange
satisfies these conditions through a specified number of steps.

\begin{theorem}\label{th:main}
Let \(X\) be any fixed ordered basis of \(\F^n\) and let \(Y\)
be a uniformly random ordered basis. A deterministic algorithm
using \(O(n^3)\) field operations finds a full serial symmetric
exchange in the prescribed order of \(X\) with probability
\[
                     1-O\big((1+\log n)n^{-1/25}\big).
\]
The implied constant is absolute. In particular \(q\) may depend
on \(n\).
\end{theorem}

If both bases are chosen independently and uniformly, one may
specify the order of \(X\) after seeing \(X\) and before seeing
\(Y\). The conclusion follows by conditioning on \(X\). Existence
is unchanged if the second basis is sampled without an order and
then labelled. The probability that the two bases have a common
vector is at most \(n^2/(q^n-1)\). Thus the asymptotic statement
also holds upon conditioning on disjoint vector sets.

There are two different ways to prescribe orders. In
Theorem~\ref{th:main} only one order is requested, chosen before
the random draw. A requirement that must hold for many orders
on the same draw calls for a separate argument. For example,
Corollary~\ref{cor:many} shows that with high probability every
subset of at most \(n/16\) labels can be exchanged in the order
inherited from \(X\). The partners may depend on the subset.

\subsection{Why the prescribed order matters}

A fixed order can fail even in dimension three. Use unit vectors
for \(X\) and take the columns of the matrix \(P\) below for \(Y\).
We also display \(Q=(P^{-1})\trp\).
\[
     P=\begin{pmatrix}0&1&1\\1&1&1\\1&0&1\end{pmatrix},
     \qquad
     Q=\begin{pmatrix}-1&0&1\\1&1&-1\\0&-1&1\end{pmatrix}.
\]
The trade \(x_i,y_j\) can go first precisely when \(P_{ij}\) and
\(Q_{ij}\) are both nonzero. The first entry is the coefficient of
\(x_i\) in \(y_j\) and the second that of \(y_j\) in \(x_i\).
The same test applies to the last trade. Just before that trade,
the two holdings are the ones we would get by doing it first and
swapping the names of the holders.
Here both \(x_1\) and \(x_3\) have just one possible partner at an
end, namely \(y_3\). The order \(x_1,x_2,x_3\) is therefore
impossible. The order \(x_2,x_1,x_3\) works with \(y_1,y_2,y_3\).
In dimension three the two end tests check both intermediate states.

\subsection{Prior work}

We use the numbering in the arXiv versions listed in the references.
The question with both orders free is usually called Gabow's
conjecture \cite{Gabow,KZ}. Kotlar and Ziv \cite[Conjecture~3.2]{KZ}
asked for a serial exchange of any chosen subset of the first basis
with a suitable subset of the second. These are questions for
matroids. B\'erczi, M\'atrav\"olgyi and Schwarcz
\cite[Theorem~1.2]{Regular} proved the full exchange result for
regular matroids with disjoint bases and both orders free.

The closest probabilistic result is due to McGuinness
\cite[Theorem~1.5]{McG}. For random bases of \(\F^n\), \(q>2\),
and a random subset of size \(s\le\ln n\) of the first basis, he
proved that a serial exchange of that subset exists with probability
tending to one. His proof uses ordered bases and tests possible
blocks of partners. Theorem~\ref{th:main} reaches all \(n\)
positions, including over the binary field. In particular, a subset
selected independently of \(Y\) may be placed first in any prescribed
order. Problem~4.1 in \cite{McG} allows the bases to be sampled
from an arbitrary binary matroid. Our result concerns uniform bases
of the entire vector space. This assumption supplies the symmetry
used below.

\subsection{The last few trades}

The matrices \(P,Q\) let us check both bases by looking at the
same rows and columns. A partner is eligible when two residual
rows have a common nonzero position. While many columns remain,
the probability that their supports are disjoint is small. This
gives a short proof that greedy exchange reaches \(n-r\) trades
with high probability whenever \(r\) tends to infinity.

The difficulty comes when the number of remaining columns is
bounded. We inspect a few rows at the bottom of both matrices
before making any trades. In these rows we find a small common
matrix \(H\). Some of its columns will be kept untouched and
others can be used when the ordinary choices run out. Once the
other columns have moved, both residual rows lie in the kernel
of a restriction of \(H\). We choose \(H\) so that any two
nonzero vectors in its kernel share a nonzero position. This
turns the last part of the argument into a deterministic one.

\section{Testing an exchange after part of the order is known}
\label{sec:expose}

Write \([t]=\{1,\ldots,t\}\), with \([0]=\varnothing\).
For a matrix \(M\), let \(M[I,J]\) denote its submatrix on rows \(I\)
and columns \(J\). A colon in either position selects all indices.
A square matrix of size zero is invertible by convention.
In the coordinates of \(X\), let \(P\) have columns
\(y_1,\ldots,y_n\), and set \(Q=P\dual\). The matrix \(P\) is
uniform on the group \(\GL_n(\F)\) of invertible matrices.

\subsection{The two basis tests}

Suppose we have exchanged the first \(t\) labels of \(X\) for the
labels in \(J\) of \(Y\). Put \(I=[t]\) and \(R=[n]\setminus J\).
By expanding along unit columns, the two holdings are bases
exactly when \(P[I,J]\) and \(P[I^c,R]\) are invertible. We will
use the equivalent condition
\begin{equation}\label{eq:cut}
          P[I,J]\ \text{and}\ Q[I,J]\ \text{are invertible}.
\end{equation}
Indeed, put \(I,J\) first in their respective orders. If the
complementary block of \(P\) is invertible, eliminating it gives
an invertible first block whose inverse is \(P^{-1}[J,I]\).
The converse follows by applying this argument to \(P^{-1}\)
with the blocks interchanged. Applying the equivalence to \(Q\)
as well shows that \eqref{eq:cut} is equivalent to invertibility
of \emph{both} trailing blocks \(P[I^c,R]\) and \(Q[I^c,R]\).

For \(M=P,Q\) and \(i>t\), eliminate the chosen columns of row \(i\)
using the first \(t\) rows. Its residual row, restricted to \(R\), is
\begin{equation}\label{eq:res}
  r_i(M)=M[i,R]-M[i,J]M[I,J]^{-1}M[I,R].
\end{equation}
At \(t=0\) the subtracted term is zero. We keep the original column
labels on these rows. An unused label \(j\) is \emph{eligible} for the
next trade if it preserves both bases. By elimination in the two
enlarged minors in \eqref{eq:cut}, this is equivalent to
\begin{equation}\label{eq:pivot}
 r_{t+1}(P)_j\ne 0\quad\text{and}\quad r_{t+1}(Q)_j\ne 0.
\end{equation}

\subsection{Looking at the last rows in advance}

Before the first step, we allow the algorithm to see the last
\(k\) rows of both matrices. Denote these blocks by \(A\) and \(B\),
respectively. Choose a set \(K\) of \(k\) labels using only \(A,B\)
such that \(A[:,K]\) and \(B[:,K]\) are invertible. We call the
labels in \(K\) protected for as long as they are held back from
exchange. The choice \(k=0\) covers the usual greedy algorithm.

In addition to the bottom blocks, at step \(i\) we reveal row \(i\)
of both matrices. All choices through step \(t\) must be determined
by these bottom blocks and the first \(t\) rows of both matrices.
The \emph{history} includes those rows and all choices made so far.
Suppose \(t<n-k\) exchanges have succeeded without using \(K\).
There are
\[
            m=n-k-t\quad\text{unrevealed rows},\qquad
            F=R\setminus K,\qquad |F|=m .
\]
The other \(k\) unused labels are protected. Throughout the paper we
write \(\ker U=\{z:Uz\trp=0\}\) for the kernel of a matrix \(U\)
in row-vector notation.

\begin{lemma}\label{lem:projection}
The rows \(r_i(P)\), \(t<i\le n-k\), form a basis of
\(\ker B[:,R]\). Similarly the rows \(r_i(Q)\) form a basis of
\(\ker A[:,R]\). Restriction to \(F\) maps each of these kernels
isomorphically onto \(\F^F\).
\end{lemma}

\begin{proof}
Before restriction to \(R\), the eliminated rows of \(P\) vanish on
\(J\). They are linear combinations of the first \(n-k\) rows of
\(P\), all orthogonal to the rows of \(B\) by \(PQ\trp=I_n\).
Hence their restrictions lie in \(\ker B[:,R]\). They are independent
since elimination preserves independence and discards only zeros
from these rows. In the equation \(B[:,R]z\trp=0\), the entries on
\(F\) determine the entries on \(K\) uniquely, since \(B[:,K]\)
is invertible. Thus the kernel has dimension \(m\) and the assertion
follows. The argument with \(P,Q\) interchanged proves the other case.
\end{proof}

\subsection{The conditional probability of missing a set}

Write \(\rho_q=(2q-1)/q^2\), the probability that two independent
uniform field elements have product zero. We will use
\(\rho=\rho_q\le 3/4\). Actual entries of the two residual rows
can be dependent. The following bound accounts for that dependence.

\begin{lemma}\label{lem:miss}
Condition on a history of positive probability as above. Let
\(S\subseteq F\) be determined by that history, with \(|S|=s\ge1\).
The conditional probability that there is no eligible label in \(S\)
at the next step is at most
\[
                     \frac{q^m\rho^s-1}{q^m-1}\le \rho^s .
\]
For \(S=F\) the bound can be sharpened to
\begin{equation}\label{eq:pm}
  p_{m,q}=\frac{(2q-1)^m-q^m-(q-1)^m}{q^m(q^m-1)} .
\end{equation}
\end{lemma}

\begin{proof}
Fix one completion of the revealed rows. Form \(m\) by \(m\) matrices
\(C,D\) from the residual rows in Lemma~\ref{lem:projection} restricted
to \(F\), in a common column order. Both matrices are invertible.
For any \(T\in\GL_m(\F)\), the map
\[
  P\longmapsto \operatorname{diag}(I_t,T,I_k)P,\qquad
  Q\longmapsto \operatorname{diag}(I_t,T\dual,I_k)Q
\]
preserves the inverse transpose relation and fixes the history.
It permutes all completions of that history. By \eqref{eq:res} it
sends \(C,D\) to \(TC,T\dual D\). Every completion has the same conditional probability since
\(P\) was uniform and the choices were determined by the revealed rows. We may therefore apply a fresh uniform \(T\) to the
fixed completion, bound the resulting probability uniformly in that
completion, and then average over completions.

Let \(u,v\) be the first rows of \(T,T\dual\). The pair is uniform
on the \((q^m-1)q^{m-1}\) ordered pairs satisfying \(uv\trp=1\).
In fact, for each such pair the remaining rows of \(T\) can be any
ordered basis of the hyperplane orthogonal to \(v\).
The two next rows on \(F\) are \(a=uC\) and \(b=vD\). Thus \(a\)
is uniform on the nonzero rows. Given \(a\), the row \(b\) is
uniform on the \(q^{m-1}\) solutions of
\[
                     aC^{-1}D\dual b\trp=1 .
\]
If \(w=w(a)\) entries of \(a\) on \(S\) are nonzero, a miss forces
those \(w\) entries of \(b\) to vanish. On that coordinate subspace
the linear functional either vanishes, giving no solutions, or has
\(q^{m-w-1}\) solutions to the equation. The conditional probability
of a miss is therefore at most \(q^{-w}\), and it is zero for \(w=m\).

Summing the weights over all rows gives
\[
        \sum_{a\in\F^m}q^{-w(a)}
          =q^{m-s}\big(1+(q-1)/q\big)^s=q^m\rho^s .
\]
Subtract one for the zero row and divide by \(q^m-1\). When \(S=F\)
we can also remove the weight \((q-1)^m q^{-m}\) of the rows
with \(w=m\) before dividing. This gives \eqref{eq:pm}.
\end{proof}

\section{What ordinary greedy exchange gives}
\label{sec:greedy}

Take \(k=0\). At each step choose the least eligible unused label.
If there is none, the algorithm stops. A stop certifies only that
the current prefix cannot be extended by the specified next row.

\begin{proposition}\label{prop:ordinary}
For \(0\le r<n\), the probability that ordinary greedy exchange fails
to complete the first \(n-r\) trades is at most
\[
              \sum_{m=r+1}^n p_{m,q}
                 \ \le\ \frac{\rho^{r+1}}{1-\rho}.
\]
The probability of completing all \(n\) trades is greater than
\(1/8\) for every \(n\ge1\) and every \(q\).
\end{proposition}

\begin{proof}
At a successful history with \(m=n-t\) rows remaining, apply
Lemma~\ref{lem:miss} with \(S=F\). Summing over the step at which
the first failure occurs proves the first estimate. Multiplying
the conditional success bounds gives a lower bound of
\(\prod_{m=1}^n(1-p_{m,q})\) for full success.

We have \(p_{1,q}=0\). If \(q\ge3\), then \(\rho\le5/9\) and the
sum of the failure bounds for \(m\ge2\) is at most \(25/36\).
For \(q=2\), the product is bounded below by
\[
     \prod_{m=1}^{10}\left(1-\frac{3^m-2^m-1}{4^m-2^m}\right)
            \left(1-4(3/4)^{11}\right)
        >\frac{1254}{10000}>\frac18 .
\]
Here the second factor subtracts the geometric tail, and the first
inequality follows by clearing denominators. For \(n<10\), adding
the extra factors still gives a lower bound.
\end{proof}

The same estimate handles several demands made on the same pair of
bases. In the next statement each demand may have its own list of
partners. We use natural logarithms unless a base is indicated.

\begin{corollary}\label{cor:many}
Let \(0<\varepsilon<\log(4/3)\) be fixed. With probability tending
to one, the following two statements hold simultaneously.
\begin{enumerate}[label=(\roman*)]
\item Every ordered list of distinct labels of \(X\) of length at most
\((\log(4/3)-\varepsilon)n/\log n\) admits a serial exchange in that
order.
\item Every subset of \(X\) of size at most \(n/16\) admits a serial
exchange in the order inherited from \(X\).
\end{enumerate}
\end{corollary}

\begin{proof}
For any fixed list of length \(\ell\), put its entries first in
the order of \(X\). Proposition~\ref{prop:ordinary} bounds its failure
probability by \(4(3/4)^{n-\ell+1}\). For (i), take the largest
allowed integer \(\ell\). Every shorter list extends to one of
length \(\ell\), and there are at most \(n^\ell\) such lists. The
union bound is at most \(4\exp(-\varepsilon n+o(n))\).
For (ii), the union bound is at most
\[
              4(n+1)(16e)^{n/16}(3/4)^{15n/16}.
\]
We used \(\binom{n}{i}\le(en/i)^i\) for \(1\le i\le n/16\).
The bound decays exponentially since \(16e(3/4)^{15}<1\).
\end{proof}

For fixed \(q\), the sum in Proposition~\ref{prop:ordinary} includes
a constant contribution from the last few steps. To get a vanishing
failure bound for a full exchange we change the rule for choosing
partners.

\section{Choosing columns for the last trades}
\label{sec:reserve}

We want a small matrix \(H\) that occurs on the same columns of
\(A\) and \(B\). Its first \(k\) columns will form an identity
matrix so that we can apply Lemma~\ref{lem:projection}. We now
describe the second property we need.

\subsection{An intersecting kernel}

The support of a vector is the set of its nonzero coordinates.
A linear subspace of a coordinate space is an \emph{intersecting
linear code} if any two nonzero vectors in it have intersecting
supports. For example, the kernel of \(H=(1\ 1\ 1)\) is intersecting
over every field. Each nonzero vector in this kernel has at least
two nonzero coordinates.

If \(H'\) is obtained from \(H\) by deleting any columns, then
inserting zeros in the deleted positions embeds \(\ker H'\) in
\(\ker H\). Hence the intersecting property passes to the kernel
of every such \(H'\). This is why we can afford to use some of
the designated columns before the last phase.

The probabilistic construction of intersecting codes is known.
See, for example, Borello, Schmid and Scotti
\cite[Theorem~3.12]{BSS}. We give the elementary counting argument
for the specific dimensions and identity block needed here.

\begin{lemma}\label{lem:code}
For \(d\ge1\) and \(k=4d\) there is a \(k\) by \(k+d\) matrix
\(H=[I_k\mid V]\) over \(\F\) with intersecting kernel. Given an
enumeration of the field, one can construct it deterministically in
\(O(kd q^{3d})\) field operations.
\end{lemma}

\begin{proof}
The kernel consists of the rows \((-zV\trp,z)\) with \(z\in\F^d\).
Consider ordered pairs \(z,z'\) of nonzero rows with disjoint
supports. There are at most \((2q-1)^d\) such pairs, since in each
coordinate at least one entry vanishes. Each pair is linearly
independent. For a uniform row \(v\in\F^d\), the pair of inner
products \(zv\trp,z'v\trp\) is uniform on \(\F^2\). The probability
that at least one is zero is \(\rho\).

Start with all these pairs. At each step take a row \(v\) of \(V\)
that leaves at most a fraction \(\rho\) of the current pairs with
at least one inner product zero. Such a row exists by averaging.
Keep only those surviving pairs. After \(k\) steps the number left
is at most
\begin{equation}\label{eq:small}
 (2q-1)^d\rho^{4d}
       =\left(\frac{(2q-1)^5}{q^8}\right)^d
       \le (243/256)^d<1 .
\end{equation}
The function \((2x-1)^5/x^8\) decreases for \(x\ge2\).
Thus no pair survives, as desired. Trying at most \(q^d\) rows
against at most \(q^{2d}\) pairs at each step proves the cost bound.
\end{proof}

\subsection{Finding the same matrix in both bottom blocks}

Choose \(H\) before sampling \(P\). A copy of \(H\) means a list
of distinct column labels whose restrictions in \(A\) and \(B\)
are both \(H\) in that order. The labels need not be consecutive.
Even when \(H\) has repeated columns, each occurrence requires
its own label.

\begin{lemma}\label{lem:find}
Let \(A,B\) be the last \(k\) rows of \(P,Q\). Write
\(N=\lfloor n/2\rfloor\) and \(L=n-N\). If \(1\le k\le L\), the
probability that a fixed \(k\) by \(w\) matrix \(H\), \(w\ge1\),
has no such copy is at most
\begin{equation}\label{eq:find}
          q^{k-L}+w\exp\big(-\lfloor N/w\rfloor q^{-2k}\big).
\end{equation}
\end{lemma}

\begin{proof}
The matrix \(A\) is uniform among full row rank matrices. Given
\(A\), the matrix \(B\) is uniform over the solutions of
\(AB\trp=I_k\). Indeed, for each solution the first \(n-k\) rows
of \(P\) can be any ordered basis of \(\ker B\). These rows,
together with \(A\), form a basis since \(AB\trp=I_k\). Conversely
each such completion forces the last \(k\) rows of \(Q\) to be \(B\).
This gives the same number of completions for every solution.

Let \(E\) be the event that the last \(L\) columns of \(A\) have
row rank \(k\). For a matrix with independent uniform entries a
union bound over nonzero linear combinations of its rows gives
\(\prob(E^c)\le(q^k-1)q^{-L}\). Conditioning on full row rank can
only reduce this probability, since \(E\) already implies full
row rank.

Conditional on \(E\), the first \(N\) columns of \(A\) are still
independent uniform columns. Given any such full \(A\) satisfying
\(E\), every specification of the first \(N\) columns of \(B\) has
the same number \(q^{k(L-k)}\) of completions to \(AB\trp=I_k\).
Indeed, the last \(L\) columns of \(A\) give a surjective linear
map onto \(\F^k\) for each of the \(k\) right hand sides.
Thus, conditional on \(E\), the first \(N\) column pairs of \(A,B\)
are independent and uniform on \(\F^k\times\F^k\).

Use \(w\) disjoint groups of \(\lfloor N/w\rfloor\) of these
positions. In the group for column \(h\) of \(H\), look for the
pair \((h,h)\). Its probability at each position is \(q^{-2k}\).
A union bound over groups, followed by adding \(\prob(E^c)\),
gives \eqref{eq:find}.
\end{proof}

The groups are used only for the probability estimate. The algorithm
may scan all the labels and take any unused matching label for each
column, with a fixed rule for ties. Distinct target columns have
disjoint sets of matches, and equal targets require only the correct
multiplicity. This selection uses the bottom blocks alone.

\section{Completing the exchange}
\label{sec:finish}

First suppose we have found the copy of \(H\) from
Lemma~\ref{lem:code}. We call its \(k\) identity labels
\emph{protected}, its other \(d\) labels \emph{spare}, and the
\(n-k-d\) labels outside the copy \emph{ordinary}. We also allow
\(d=k=0\), in which case all labels are ordinary. All ties in
the following rule are settled by the least original label.

\begin{enumerate}[label=\textbf{\arabic*.}]
\item \textbf{Use the ordinary labels.}
As long as any ordinary label remains, reveal the next row of both
matrices. Choose an eligible ordinary label if possible. Otherwise
choose an eligible unused spare. If neither exists, stop with
failure. Keep the protected labels untouched throughout this step.
\item \textbf{Release the protected labels.}
Once all ordinary labels have moved, choose any eligible unused
label at each row through row \(n-k\), revealing the rows in order.
\item \textbf{Order the bottom block.}
For the last \(k\) rows, choose the remaining labels backwards by
elimination, as described below. Append them in forward order.
\end{enumerate}

An \emph{ordinary miss} is a turn in step 1 with no eligible ordinary
label. Such a turn uses a spare or ends in failure. We will bound
the probability of failure even when more than one miss occurs
with the same number of ordinary labels left.

\subsection{Why the last two steps always work}

\begin{lemma}\label{lem:finish}
If step 1 finishes all the ordinary labels, the prescribed order
can be completed by steps 2 and 3.
\end{lemma}

\begin{proof}
Suppose \(t<n-k\) trades have succeeded and all remaining labels
lie in the copy of \(H\). On the remaining set \(R\), the matrices
\(A[:,R]\) and \(B[:,R]\) are equal to the same restriction of
\(H\), up to a common column order. As in the orthogonality argument
of Lemma~\ref{lem:projection}, \(r_{t+1}(P)\) and \(r_{t+1}(Q)\)
are in the kernel of that restriction. Each is nonzero since
the original row is independent of the first \(t\) rows of its
matrix. The kernel is intersecting by zero extension. Thus an
eligible label exists by \eqref{eq:pivot}. This argument can be
repeated after a protected label moves. It uses no assumption
about the identity columns still being present.

At \(t=n-k\), the trailing blocks \(P[I^c,R]\) and \(Q[I^c,R]\)
are the same \(k\) by \(k\) matrix, invertible by \eqref{eq:cut}
and its trailing version. Call it \(W\). We order its columns so
that every square trailing block is invertible. For \(k>0\) choose
a nonzero entry in the last row, put its column last and clear
the entries above it using the last row. The remaining upper left
block is invertible. Repeat there. Indeed, after the first clearing
operation each trailing determinant equals the chosen pivot times
the corresponding smaller trailing determinant, and the clearing
preserves those determinants. The induction starts with the empty
matrix. In this common column order all trailing tests for both
\(P\) and \(Q\) hold. These are exactly the tests for the remaining
cuts.
\end{proof}

\subsection{The probability of running out of choices}

\begin{lemma}\label{lem:abort}
Conditional on any bottom blocks for which the prescribed copy was
found, the probability of stopping in step 1 is at most
\begin{equation}\label{eq:abort}
 C_0(d+1)\rho^{d+1},\qquad
 C_0=\prod_{j=1}^{\infty}\big(1-(3/4)^j\big)^{-1}<\infty .
\end{equation}
\end{lemma}

\begin{proof}
Suppose \(s\ge1\) ordinary labels remain and \(h\) spares have
already moved. There are \(m=s+d-h\) free labels. By
Lemma~\ref{lem:miss}, the conditional probability of an ordinary
miss is at most \(\rho^s\). The probability of failure on this
turn is at most \(\rho^{s+d-h}\), by taking all free labels for \(S\).
Both bounds apply to every successful history up to this turn.

For a run that stops after using exactly \(h\) spares, record the
numbers of ordinary labels remaining at the \(h\) uses of a spare
and at the final failure. This gives a sequence
\[
                 s_1\ge s_2\ge\cdots\ge s_{h+1}\ge1 .
\]
The sequence specifies the times of all misses. The \(i\)-th miss
occurs after \(n-k-d-s_i\) ordinary trades and \(i-1\) spare trades.
For example, the sequence \(3,3,1\) uses two spares at consecutive
turns and then makes two ordinary trades before stopping.

For a fixed sequence, multiply the successive conditional bounds
on spare uses and the final failure, bounding all ordinary success
probabilities by one. Equivalently, apply the bounds at each
specified time after summing over histories that reach it. The
result is at most
\[
                 \rho^{\,d-h+s_1+\cdots+s_{h+1}} .
\]
This uses no independence of the misses. For \(a=h+1\), summing
over all weakly decreasing positive sequences gives
\[
 \sum_{s_1\ge\cdots\ge s_a\ge1}\rho^{s_1+\cdots+s_a}
     =\rho^a\prod_{j=1}^a(1-\rho^j)^{-1}.
\]
Indeed, the variables \(s_j-s_{j+1}\) for \(j<a\) and \(s_a-1\)
are nonnegative, with weights \(j\) and \(a\) in the exponent.
The contribution for fixed \(h\) is at most
\(C_0\rho^{d+1}\). The product for \(C_0\) converges because
\(\sum_{j\ge1}(3/4)^j\) converges. Sum over \(0\le h\le d\).
\end{proof}

\subsection{Parameters and running time}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let \(d\) be the largest nonnegative integer with \(q^{10d}\le n\).
Set \(k=4d\) and \(w=5d\). For \(d\ge1\), construct \(H\) by
Lemma~\ref{lem:code}, look for its copy and report failure if none
exists. For \(d=0\), take the empty copy without searching. Run the
three steps above.

Lemmas~\ref{lem:finish} and \ref{lem:abort} bound the failure
probability after a copy has been found. By \eqref{eq:small},
\(\rho^5<q^{-2}\), so
\[
               \rho^{d+1}<q^{-2(d+1)/5}<n^{-1/25}.
\]
The last inequality follows from \(n<q^{10(d+1)}\), including
when \(d=0\). Since \(d\le(\log_2 n)/10\), the bound
\eqref{eq:abort} is \(O((1+\log n)n^{-1/25})\).

For \(d\ge1\), we have \(n\ge 2^{10}\), \(k\le L\),
\(q^{2k}\le n^{4/5}\) and \(w\le(\log_2 n)/2\).
In \eqref{eq:find} the first term is at most \(n^{2/5}2^{-n/2}\).
Also \(\lfloor N/w\rfloor\ge n/(4w)\) for these parameters.
Thus the second term is at most
\[
                   w\exp\big(-n^{1/5}/(4w)\big).
\]
Both terms decay faster than any fixed inverse power of \(n\),
uniformly in \(q\). Adding the two sources of failure proves the
probability estimate.

Computing coordinates, forming \(Q\), and maintaining both sets of
residual rows by Gaussian elimination cost \(O(n^3)\) field
operations in total. At each pivot only the rows yet to be tested
above the bottom block need updating. The original bottom blocks
are kept unchanged. For \(d\ge1\), constructing \(H\) costs
\(O(kd q^{3d})=O((\log n)^2 n^{3/10})\) field operations.
Finding the copy by direct comparison costs \(O(nkw)\) entry
comparisons. The last elimination takes \(O(k^3)\) field operations.
As usual, we count field operations and assume a representation in
which we can enumerate the field when needed. No enumeration is
needed for \(d=0\).
\end{proof}

The bound on the failure probability is asymptotic. For example,
over the binary field our choice gives no reserve until \(n=1024\).
We have made no attempt to optimize the exponent. Two questions
remain. Does ordinary greedy exchange itself finish with probability
tending to one over a fixed field? Which distributions on bases
besides the uniform distribution on the full vector space allow
a similar bound for all \(n\) trades?

\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{abbrv}
\bibliography{references}
\end{document}